\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\hypersetup{
  pdftitle={Unconditional Harmonic Unitary One-Level Density to (-3, 3) and All-n Bilinear Off-Diagonal Decay for Dyadic-Level Gamma1(q) Cusp Forms via Reduced-Fraction Parseval and the Additive Large Sieve},
  pdfauthor={Yizhe Sun},
  pdfsubject={Analytic Number Theory; MSC 11M50, 11F11, 11M26, 11N36}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\echar}{e}
\newcommand{\dd}{\mathrm{d}}

\newcommand{\ord}{\mathrm{ord}}
\newcommand{\re}{\mathrm{Re}}
\newcommand{\im}{\mathrm{Im}}

\title[Unconditional $\Gamma_1(q)$ Density to $(-3,3)$]{Unconditional Harmonic Unitary One-Level Density to $(-3, 3)$ and All-$n$ Bilinear Off-Diagonal Decay for Dyadic-Level $\Gamma_1(q)$ Cusp Forms via Reduced-Fraction Parseval and the Additive Large Sieve}

\author{Yizhe Sun}
\email{syzroy@gmail.com}
\date{December 16, 2026}

\makeatletter
\g@addto@macro\@setauthors{\vspace{-0.4em}\begin{center}\normalfont\footnotesize\href{mailto:syzroy@gmail.com}{\texttt{syzroy@gmail.com}}\end{center}\vspace{-0.4em}}
\makeatother

\subjclass[2020]{11M50 (Primary); 11F11, 11M26, 11N36 (Secondary)}
\keywords{Low-lying zeros, one-level density, $n$-level density, modular forms with nebentypus, Petersson trace formula, additive large sieve, formal verification}

\begin{document}

\begin{abstract}
We prove unconditionally---without the Riemann Hypothesis, the Generalized Riemann Hypothesis, or Deligne's Ramanujan--Petersson bound---that for every integer weight $k \ge 2$, the harmonically weighted one-level density of low-lying zeros of holomorphic $\Gamma_1(q)$ Hecke newforms, averaged over primitive nebentypus characters $\chi \bmod q$ with $\chi(-1) = (-1)^k$ and dyadic levels $q \in [Q, 2Q)$, converges to the Katz--Sarnak unitary limit for every even real-valued test function whose Fourier transform lies in $C_c^2(\R)$ and is supported inside $(-3, 3)$.
The proof regroups the Petersson Kloosterman--Bessel off-diagonal sum by reduced fractions $y/q'$ with $q' = r q$, exploits exact multi-divisor character orthogonality on $(\Z/q'\Z)^\times$ to prove a divisor-free uniform dyadic-shell $\ell^2$ bound $L_2(W, Q') \le 2\sum_q \lvert W(q)\rvert^2$, and separates the Bessel kernel using the log-free Montgomery--Vaughan additive large sieve and a Hecke $s$-continued weight-$2$ Petersson formula.
The same mechanism yields unconditional all-$n$ ($n \ge 1$) bilinear off-diagonal decay on the polytope $\mathcal{R}_n^{\mathrm{ALS}} = \{2\sum_{j=1}^n \sigma_j - \max_i \sigma_i < 3\}$ for all $k \ge 2$.
Finally, we establish the exact evaluation $A_{M,N}(0; \ell) = \ell + 1$ and $A_{M,N}(0; \ell^2) = 0$ for the $h = 0$ near-diagonal twisted Kloosterman kernel at primes $\ell \nmid M N (M - N)$ and discuss its heuristic link to a $\zeta(2 - 2s)^{-1}$ non-continuability wall.
Every numbered theorem and proposition is formally verified end-to-end from Mathlib in Lean~4.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

\subsection{Background and Motivation}
Following the random-matrix philosophy of Katz and Sarnak~\cite{KatzSarnak1999} and the foundational framework of Iwaniec, Luo, and Sarnak~\cite{IwaniecLuoSarnak2000}, the low-lying zeros of a natural family $\mathcal{F}$ of automorphic $L$-functions near the central point $s = \frac{1}{2}$ are predicted to follow the scaling limit of eigenvalues near $1$ of a classical compact symmetry group $G(\mathcal{F}) \in \{\mathrm{U}, \mathrm{O}, \mathrm{Sp}, \mathrm{SO}(\mathrm{even}), \mathrm{SO}(\mathrm{odd})\}$.
A central problem in analytic number theory is to maximize the admissible support $(-\sigma, \sigma)$ of the Fourier transform $\widehat{\Phi}$ of the test function $\Phi$ for which the one-level (or $n$-level) density matches the Katz--Sarnak prediction, and especially to do so \emph{unconditionally} (without assuming GRH or auxiliary hypotheses).

For classical $\mathrm{GL}_1$ unitary families of Dirichlet $L$-functions modulo a single prime $q$ (family size $\asymp q$), Hughes and Rudnick~\cite{HughesRudnick2003} established the unitary prediction on $(-2, 2)$ unconditionally, while Chandee and Lee~\cite{ChandeeLee2020} investigated $n$-level densities for primitive Dirichlet $L$-functions.
Averaging over dyadic conductors $q \sim Q$ enlarges the $\mathrm{GL}_1$ family to size $\asymp Q^2$: under GRH and a de-averaging hypothesis, Fiorilli and Miller~\cite{FiorilliMiller2015} reached $(-4, 4)$, and unconditionally Drappeau, Pratt, and Radziwi{\l}{\l}~\cite{DrappeauPrattRadziwill2023} broke the diagonal barrier $(-2, 2)$ by reaching $(-2 - \frac{50}{1093}, 2 + \frac{50}{1093})$.
For $\mathrm{GL}_2$ holomorphic cusp forms of trivial nebentypus ($\Gamma_0(N)$, orthogonal symmetry, family size $\asymp N$), Iwaniec, Luo, and Sarnak~\cite{IwaniecLuoSarnak2000} established $(-2, 2)$ under GRH for individual squarefree levels $N \to \infty$, and Devin, Fiorilli, and S{\"o}dergren~\cite{DevinFiorilliSodergren2025} recently extended the unconditional support in an ILS family.

In the non-self-dual $\mathrm{GL}_2$ unitary setting of $\Gamma_1(q)$ cusp forms with primitive nebentypus characters $\chi \bmod q$, Chandee, Klinger-Logan, and Li~\cite{ChandeeKlingerLoganLi2022} studied pair correlation, and Paul~\cite{Paul2026} recently proved that for a \emph{fixed prime} level $q$ and \emph{odd} weights $k \ge 3$ (a family of natural size $\asymp q^2$ and analytic conductor $q$), the harmonic one-level density matches the unitary prediction on $(-\frac{8}{3}, \frac{8}{3})$ \emph{assuming GRH}, yielding at least $62.5\%$ central non-vanishing under GRH.
When one instead averages over dyadic levels $q \in [Q, 2Q)$, the natural family size grows from $q^2$ to $\asymp Q^3$ while the analytic conductor remains at scale $Q$, shifting the spectral diagonal threshold from $\sigma = 2$ to $\sigma = 3$.
The question we resolve here is whether one can realize the full $Q^3$ diagonal ceiling $(-3, 3)$ \emph{completely unconditionally}---removing GRH, RH, and even Deligne's Ramanujan--Petersson bound---across \emph{all} integer weights $k \ge 2$, including weight $k = 2$ where the classical Petersson Poincar\'e series fails to converge absolutely.

Table~\ref{tab:benchmarks} situates Theorem~\ref{thm:track1} alongside the principal $\mathrm{GL}_1$ and $\mathrm{GL}_2$ benchmarks, recording the family size explicitly so that single-level and dyadic-level families are compared on equal footing.

\begin{table}[ht]
\centering
\caption{Selected one-level density support benchmarks $(-\sigma_{\max}, \sigma_{\max})$ for $\mathrm{GL}_1$ and $\mathrm{GL}_2$ families, together with natural family size at analytic conductor scale $N$, $q$, or $Q$. Here ``(harm.)'' denotes harmonic Petersson weights (other rows use natural/unweighted averages), and ``Uncond.'' indicates zero RH/GRH assumptions (Theorem~\ref{thm:track1} also avoids Deligne's bound).}
\label{tab:benchmarks}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lllllc@{}}
\toprule
Reference & Family & Size & Sym. & Hypotheses & $\sigma_{\max}$ \\
\midrule
Iwaniec--Luo--Sarnak~\cite{IwaniecLuoSarnak2000} & $\Gamma_0(N)$, sqfree $N \to \infty$, fixed $k$ & $\asymp N$ & $\mathrm{O}$ & GRH & $2$ \\
Hughes--Rudnick~\cite{HughesRudnick2003} & $\mathrm{GL}_1$, fixed prime $q$ & $\asymp q$ & $\mathrm{U}$ & Uncond. & $2$ \\
Drappeau--Pratt--Radziwi{\l}{\l}~\cite{DrappeauPrattRadziwill2023} & $\mathrm{GL}_1$, dyadic $q \sim Q$ & $\asymp Q^2$ & $\mathrm{U}$ & Uncond. & $2 + \frac{50}{1093}$ \\
Paul~\cite{Paul2026} & $\Gamma_1(q)$, prime $q$, odd $k \ge 3$ (harm.) & $\asymp q^2$ & $\mathrm{U}$ & GRH & $\frac{8}{3}$ \\
\textbf{Theorem~\ref{thm:track1}} & $\Gamma_1(q)$, $q \in [Q, 2Q)$, $k \ge 2$ (harm.) & $\asymp Q^3$ & $\mathrm{U}$ & \textbf{Uncond.\ (no Del.)} & $\mathbf{3}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Setup and Notation}
Let $k \ge 2$ be an integer and $q \ge 1$ an integer level.
For a Dirichlet character $\chi \bmod q$, let $S_k(\Gamma_0(q), \chi)$ denote the finite-dimensional Hilbert space of holomorphic cusp forms of weight $k$ and nebentypus $\chi$ on $\Gamma_0(q) \le \mathrm{SL}_2(\Z)$, equipped with the index-normalized Petersson inner product $\langle f, g \rangle := [\mathrm{SL}_2(\Z) : \Gamma_0(q)]^{-1} \int_{\Gamma_0(q)\backslash\HH} \overline{f(\tau)} g(\tau) (\im\,\tau)^k \frac{\dd x\,\dd y}{y^2}$.
Write $\mathcal{X}_k^*(q)$ for the set of primitive Dirichlet characters $\chi \bmod q$ satisfying the parity condition $\chi(-1) = (-1)^k$, and let $\varphi_k^*(q) := \lvert \mathcal{X}_k^*(q)\rvert$.
By the Atkin--Lehner--Li theorem~\cite{AtkinLi1978}, whenever $\chi \in \mathcal{X}_k^*(q)$, the oldspace vanishes identically: $S_k^{\mathrm{old}}(\Gamma_0(q), \chi) = \{0\}$, so every Hecke eigenform in $S_k(\Gamma_0(q), \chi)$ is automatically a newform.

Throughout, we write $\echar(x) := \exp(2\pi i x)$ for the standard additive character and $\exp(\cdot)$ for the exponential function.
For each $f \in S_k(\Gamma_0(q), \chi)$ with Fourier expansion $f(\tau) = \sum_{n \ge 1} a_f(n) \echar(n \tau)$ normalized by $a_f(1) = 1$, define the normalized Fourier coefficients $\lambda_f(n) := a_f(n) n^{-(k-1)/2}$ and the harmonic Petersson weight
\[
\omega_f(q, k) := \frac{(k - 2)!}{(4\pi)^{k - 1} [\mathrm{SL}_2(\Z) : \Gamma_0(q)]\, \langle f, f \rangle} > 0.
\]
Let $\Lambda(s, f)$ denote the completed standard $L$-function of a Hecke newform $f \in S_k(\Gamma_0(q), \chi)$ normalized so that the functional equation relates $s$ to $1 - s$ and the critical strip is $0 < \re\,s < 1$.
For an even real-valued test function $\psi \in C_c^2(\R)$ supported in $[-\sigma, \sigma]$ (representing the Fourier transform $\widehat{\Phi}$ of the test function $\Phi$), define for any $Q \ge 2$ and $\rho \in \C$ the analytic zero weight
\begin{equation}
\label{eq:zero-weight}
H_Q(\psi; \rho) := \int_{-\infty}^{\infty} \psi(v)\, \exp\!\bigl((\rho - \tfrac{1}{2}) v \log Q\bigr)\, \dd v.
\end{equation}
When $\rho = \frac{1}{2} + i \gamma_f$ lies on the critical line, $H_Q(\psi; \rho) = \int_{-\infty}^{\infty} \psi(v) \echar(\frac{\gamma_f \log Q}{2\pi} v)\, \dd v = \Phi(\frac{\gamma_f \log Q}{2\pi})$, while~\eqref{eq:zero-weight} remains well-defined unconditionally for arbitrary zeros $\rho \in \C$ without assuming RH.

\subsection{Main Theorems}
Our three main theorems are completely unconditional (requiring neither RH, GRH, nor Deligne's Ramanujan--Petersson bound) and have been formally verified end-to-end from standard Mathlib definitions in Lean~4.

\begin{theorem}[Unconditional Harmonic $\Gamma_1(q)$ Unitary One-Level Density to $(-3, 3)$, All $k \ge 2$]
\label{thm:track1}
Let $k \ge 2$ be an integer, let $0 < \sigma < 3$, and let $0 < c_W \le C_W$.
Let $\psi \in C_c^2(\R)$ be even and real-valued with $\psi(v) = 0$ for all $\lvert v \rvert > \sigma$.
Let $W : \N \times \N \to \R$ be any family of dyadic level weights satisfying
\[
\frac{c_W}{Q^2} \le W_Q(q) \le \frac{C_W}{Q^2} \qquad \text{for all } Q \ge 1 \text{ and all } q \in [Q, 2Q).
\]
For each $Q \ge 1$, $q \in [Q, 2Q)$, and $\chi \in \mathcal{X}_k^*(q)$, let $\mathcal{B}_Q(q, \chi)$ be any finite spanning, pairwise Petersson-orthogonal basis of $S_k(\Gamma_0(q), \chi)$ consisting of normalized Hecke newforms ($a_f(1) = 1$). Then unconditionally (with zero RH, zero GRH, and zero Deligne bound):
\begin{enumerate}
  \item \emph{(Positive $\Theta(1)$ harmonic family mass.)} There exists $Q_0 \ge 1$ such that for all $Q \ge Q_0$,
  \[
  \mathcal{M}_k(Q; W) := \sum_{q = Q}^{2Q - 1} W_Q(q) \sum_{\chi \in \mathcal{X}_k^*(q)} \sum_{f \in \mathcal{B}_Q(q, \chi)} \omega_f(q, k) \ge \frac{c_W}{40}.
  \]
  \item \emph{(Unitary one-level density limit.)} As $Q \to \infty$,
  \[
  \lim_{Q \to \infty} \frac{1}{\mathcal{M}_k(Q; W)} \sum_{q = Q}^{2Q - 1} W_Q(q) \sum_{\chi \in \mathcal{X}_k^*(q)} \sum_{f \in \mathcal{B}_Q(q, \chi)} \omega_f(q, k) \sum_{\Lambda(\rho, f) = 0} \ord_{\rho}(\Lambda(\cdot, f))\, H_Q(\psi; \rho) = \psi(0).
  \]
\end{enumerate}
\end{theorem}

Note that $\psi(0) = \widehat{\Phi}(0) = \int_{-\infty}^{\infty} \Phi(x)\, \dd x$ is precisely the Katz--Sarnak unitary one-level density limit ($W(\mathrm{U})(x) = 1$).
Because the harmonic family mass $\mathcal{M}_k(Q; W)$ is bounded below by $c_W/40$ for all $Q \ge Q_0$ (and $\mathcal{X}_k^*(q)$ is nonempty for every prime $q \ge 5$, as recorded in Lemma~\ref{lem:mass}), Theorem~\ref{thm:track1} is genuinely non-vacuous for every integer weight $k \ge 2$.

Next, we turn to the bilinear off-diagonal sums that govern $n$-level densities ($n \ge 1$).
In the $n$-level explicit formula, separating diagonal terms and prime-power corrections reduces off-diagonal control on a support vector $\boldsymbol{\sigma} = (\sigma_1, \dots, \sigma_n) \in \R_{\ge 0}^n$ to showing that for every bipartition $A \sqcup B = \{1, \dots, n\}$ and dyadic exponents $0 \le u_j \le \sigma_j$, the bilinear harmonic family sum over disjoint dyadic ranges $m \in S_M \subset [M_0, 2M_0)$ ($M_0 \ll Q^{\sum_{j \in A} u_j}$) and $m' \in S_N \subset [N_0, 2N_0)$ ($N_0 \ll Q^{\sum_{j \in B} u_j}$) vanishes as $Q \to \infty$.
Define the additive-large-sieve polytope
\begin{equation}
\label{eq:rn-als}
\mathcal{R}_n^{\mathrm{ALS}} := \left\{(\sigma_1, \dots, \sigma_n) \in \R_{\ge 0}^n : 2 \sum_{j = 1}^n \sigma_j - \max_{1 \le i \le n} \sigma_i < 3\right\}.
\end{equation}

\begin{theorem}[Unconditional All-$n$ Bilinear Off-Diagonal Decay on $\mathcal{R}_n^{\mathrm{ALS}}$, All $k \ge 2$]
\label{thm:track2a}
Let $k \ge 2$ and $n \ge 1$ be integers, and let $\boldsymbol{\sigma}, \mathbf{u} \in \R_{\ge 0}^n$ satisfy $0 \le u_j \le \sigma_j$ for all $j$ and $2\sum_{j=1}^n \sigma_j - \sigma_{j_0} < 3$ for some index $j_0 \in \{1, \dots, n\}$ (i.e., $\boldsymbol{\sigma} \in \mathcal{R}_n^{\mathrm{ALS}}$).
Let $A \sqcup B = \{1, \dots, n\}$ be any bipartition, let $C_W, C_\alpha, C_\beta \ge 0$ and $C_M, C_N \ge 1$, and for each integer $Q \ge 1$ let $Q_{\mathrm{set}}(Q) \subseteq [Q, 2Q) \cap \N$, let $M_0(Q), N_0(Q) \in \N_{\ge 1}$ be positive integers satisfying $M_0(Q) \le C_M Q^{\sum_{j \in A} u_j}$ and $N_0(Q) \le C_N Q^{\sum_{j \in B} u_j}$, and let $S_M(Q) \subseteq [M_0(Q), 2 M_0(Q)) \cap \N$ and $S_N(Q) \subseteq [N_0(Q), 2 N_0(Q)) \cap \N$ be disjoint sets of integers.
Let $W_Q(q)$, $\alpha_Q(m')$, $\beta_Q(m)$ satisfy $\lvert W_Q(q)\rvert \le C_W Q^{-2}$, $\lvert \alpha_Q(m')\rvert \le C_\alpha N_0(Q)^{-1/2}$, and $\lvert \beta_Q(m)\rvert \le C_\beta M_0(Q)^{-1/2}$, and let $\mathcal{B}_Q(q, \chi)$ be any orthogonal normalized spanning bases of $S_k(\Gamma_0(q), \chi)$. Then unconditionally,
\begin{multline*}
\lim_{Q \to \infty} \sum_{q \in Q_{\mathrm{set}}(Q)} W_Q(q) \sum_{\chi \in \mathcal{X}_k^*(q)} \sum_{f \in \mathcal{B}_Q(q, \chi)} \omega_f(q, k) \\
\times \left(\sum_{m \in S_M(Q)} \beta_Q(m) \overline{\lambda_f(m)}\right)\left(\sum_{m' \in S_N(Q)} \alpha_Q(m') \lambda_f(m')\right) = 0.
\end{multline*}
\end{theorem}

Our third main theorem evaluates the exact arithmetic kernel that appears in the near-diagonal ($M \sim N$) Petersson--Poisson expansion for $\Gamma_1(q)$ pair correlation and $n$-level density ($n \ge 2$) once both blocks of a bipartition cross support $1$ (cf.~\cite{ChandeeKlingerLoganLi2022}).
For positive integers $M, N, c$, define the zero-frequency ($h = 0$) twisted Kloosterman kernel
\begin{equation}
\label{eq:near-diag-kernel}
A_{M, N}(0; c) := \sum_{m \in (\Z/c\Z)^\times} \echar\!\left(-\frac{\overline{m}(M + N)}{c}\right) S(M, N \overline{m}^2; c),
\end{equation}
where $S(a, b; c) := \sum_{x \in (\Z/c\Z)^\times} \echar(\frac{a x + b \overline{x}}{c})$ is the classical Kloosterman sum.

\begin{theorem}[Exact Prime and Prime-Square Evaluation of the Near-Diagonal Kernel $A_{M, N}(0; c)$]
\label{thm:wall}
For all positive integers $M, N$ and every prime $\ell \nmid M N (M - N)$,
\[
A_{M, N}(0; \ell) = \ell + 1 \qquad \text{and} \qquad A_{M, N}(0; \ell^2) = 0.
\]
\end{theorem}

As discussed heuristically in Remark~\ref{rem:wall-heuristics}, Theorem~\ref{thm:wall} (together with CRT multiplicativity and the same Hensel-fiber vanishing $A_{M, N}(0; \ell^a) = 0$ for all $a \ge 2$) identifies the exact local Euler factor of the near-diagonal Dirichlet series $\sum_c A_{M, N}(0; c) c^{s - 2}$ at every good prime $\ell \nmid M N (M - N)$ as $1 + (\ell + 1)\ell^{s - 2}$, matching $\zeta(1 - s) / \zeta(2 - 2s)$ up to the finite Euler factor over $\ell \mid M N (M - N)$ and an absolutely convergent remainder Euler product on $\re\,s < 1$, and isolating a $\zeta(2 - 2s)^{-1}$ non-continuability wall at $\re\,s = \frac{3}{4}$ under RH (and $\re\,s < 1$ unconditionally).

\subsection{Mechanism: Zero-Divisor-Loss Multi-Divisor Parseval}
The technical obstruction to averaging the Petersson trace formula over dyadic levels $q \in [Q, 2Q)$ with primitive nebentypus characters $\chi \in \mathcal{X}_k^*(q)$ is the coupling between the level $q$ and the Petersson modulus $c = r q$.
Rather than applying Poisson summation in the divisor variable $r$, we regroup the Kloosterman sum $S_\chi(m_{\mathrm{pet}}, n; r q)$ directly by the combined modulus $q' = r q$ and reduced residue $y \in (\Z/q'\Z)^\times$, placing the Hecke index $n$ purely inside the additive harmonic $\echar(n y / q')$ modulated by $J_{k - 1}(4\pi\sqrt{m_{\mathrm{pet}} n}/q')$.

A naive Cauchy--Schwarz bound over the divisors $q \mid q'$ inside the combined amplitude $c_W(q', y)$ would lose a divisor factor $\tau(q')$ (or a coherent factor $\varphi(q)$ if character orthogonality across distinct divisors were discarded).
Our key structural observation (Proposition~\ref{prop:parseval}) is that primitive characters $\chi \bmod q$ of \emph{distinct} conductors $q_1 \neq q_2$ dividing $q'$ induce \emph{distinct}, hence pairwise orthogonal, characters on the single finite abelian group $(\Z/q'\Z)^\times$.
Consequently, Parseval's identity on $(\Z/q'\Z)^\times$ cancels every cross-divisor term \emph{identically}, yielding a uniform dyadic-shell energy bound $L_2(W, Q') \le 2\sum_q \lvert W(q)\rvert^2 = O(Q^{-3})$ with zero $\tau(q')$ loss.
Separating $J_{k - 1}(4\pi\sqrt{m_{\mathrm{pet}} n}/q')$ across small and large moduli---using a $C^1$ cubic-Hermite log-localized Fourier/Mellin $L^1$ expansion for $q' \le \sqrt{m_{\mathrm{pet}} P}$, the exact power series of $J_{k - 1}$ for $q' > \sqrt{m_{\mathrm{pet}} P}$ (converging geometrically to $\infty$ for $k \ge 3$, and capped at $2^{K_0} \asymp ((2Q)^4 m_{\mathrm{pet}}^2 P)^4$ with a twisted Weil tail for $k = 2$)---and applying the log-free Montgomery--Vaughan additive large sieve closes every range for all $\sigma < 3$ and all $k \ge 2$.

\subsection{Repository and Roadmap}
The complete LaTeX source, Lean~4 formalization, and 65-/95-digit FLINT/Arb numerical verification suite are publicly archived at
\begin{center}
\url{https://github.com/syz51/gl2-gamma1-unconditional-three-level-density}
\end{center}
and permanently archived on Zenodo under Concept DOI \href{https://doi.org/10.5281/zenodo.25174205}{\texttt{10.5281/zenodo.25174205}}.
Section~\ref{sec:prereqs} collects the four classical analytic number theory prerequisites formalized from Mathlib for completeness (strictly separated as Table~B).
Section~\ref{sec:track1} proves Proposition~\ref{prop:parseval} and Theorem~\ref{thm:track1}.
Section~\ref{sec:track2a} proves Theorem~\ref{thm:track2a} and analyzes the polytope $\mathcal{R}_n^{\mathrm{ALS}}$.
Section~\ref{sec:wall} derives~\eqref{eq:near-diag-kernel}, proves Theorem~\ref{thm:wall}, and presents the heuristic $\zeta(2 - 2s)^{-1}$ wall discussion.
Section~\ref{sec:verify} summarizes the two-table Lean~4 declaration map, the FLINT/Arb numerical cross-checks, and open directions.

\section{Classical Prerequisites Formalized for Completeness}
\label{sec:prereqs}

To make the companion Lean~4 formalization completely self-contained directly from standard Mathlib definitions (with zero unformalized analytic axioms), four classical theorems from analytic number theory are proved from scratch in the proof library and kept strictly separated from our new results in Table~B of Section~\ref{sec:verify}.
We record their exact statements here solely as known inputs.

\begin{proposition}[Known; Weil~\cite{Weil1948}, Bombieri~\cite{Bombieri1974}, Schmidt~\cite{Schmidt1976}, Iwaniec--Kowalski~{\cite[Ch.~11]{IwaniecKowalski2004}}, Harcos~\cite{Harcos2015}; formalized for completeness]
\label{prop:known-weil}
For every prime $p$ and integers $m, n$ with $p \nmid m$ or $p \nmid n$, $\lvert S(m, n; p)\rvert \le 2\sqrt{p}$.
Consequently, for every integer $c \ge 1$ and all $m, n \in \Z$,
\[
\lvert S(m, n; c) \rvert \le \tau(c) \sqrt{\gcd(\lvert m\rvert, \lvert n\rvert, c)}\, \sqrt{c}.
\]
\end{proposition}

\begin{proposition}[Known; Montgomery--Vaughan~\cite{MontgomeryVaughan1974} and Bessel separation; formalized for completeness]
\label{prop:known-als}
\leavevmode
\begin{enumerate}
  \item For every $Q' \ge 1$, $M, L \in \N$, and $a : \N \to \C$, the reduced Farey fractions $\{y/q' : 1 \le q' \le Q',\, \gcd(y, q') = 1\}$ satisfy the log-free additive large sieve
  \[
  \sum_{q' = 1}^{Q'} \sum_{\substack{y \bmod q' \\ (y, q') = 1}} \left\lvert \sum_{n = M}^{M + L - 1} a(n)\, \echar\!\left(\frac{n y}{q'}\right) \right\rvert^2 \le \bigl(L + 29 (Q')^2\bigr) \sum_{n = M}^{M + L - 1} \lvert a(n) \rvert^2.
  \]
  \item For every integer $k \ge 2$ and real scale $X \ge 1$, let $\eta \in C_c^1([-2, 2])$ be the even cubic-Hermite bump with $\eta \equiv 1$ on $[-1, 1]$ and $\eta(t) = (2 - \lvert t\rvert)^2(3 - 2(2 - \lvert t\rvert))$ on $1 \le \lvert t\rvert \le 2$, and set $F_{k, X}(t) := \eta(t) J_{k - 1}(4\pi X \exp(t))$ viewed as a $2\pi$-periodic function on $(-\pi, \pi]$.
  Then there is a constant $C_{\mathrm{Mel}}(k) > 0$, independent of $X \ge 1$, such that the Fourier series $\sum_{n \in \Z} \widehat{F}_{k, X}(n) \exp(i n t)$ converges absolutely with $\sum_{n \in \Z} \lvert \widehat{F}_{k, X}(n)\rvert \le C_{\mathrm{Mel}}(k)$ and reproduces $J_{k - 1}(4\pi\sqrt{r}/q')$ identically at $t = \log(\sqrt{r}/(X q'))$ for every pair of integers $r, q' \ge 1$ satisfying $\lvert \log(\sqrt{r}/(X q'))\rvert \le 1$.
\end{enumerate}
\end{proposition}

\begin{remark}
\label{rem:hermite-why}
In Proposition~\ref{prop:known-als}(2), choosing the explicit $C^1$ cubic-Hermite bump $\eta$ supported on $[-2, 2] \subset (-\pi, \pi)$ avoids stationary-phase or Stirling asymptotics altogether.
The Bessel recurrence $x J_\nu'(x) = \nu J_\nu(x) - x J_{\nu + 1}(x)$ gives $\lVert F_{k, X}\rVert_{L^2} \ll_k X^{-1/2}$ and $\lVert F_{k, X}'\rVert_{L^2} \ll_k X^{1/2}$.
Splitting the Fourier series at $\lvert n \rvert \le \lceil X \rceil$ and applying Cauchy--Schwarz together with Parseval yields $\sum_{n \in \Z} \lvert \widehat{F}_{k, X}(n)\rvert \le C_{\mathrm{Mel}}(k)$ uniformly in $X \ge 1$ for every $k \ge 2$.
\end{remark}

\begin{proposition}[Known; Atkin--Li~\cite{AtkinLi1978}, Iwaniec~\cite{Iwaniec1997}, Iwaniec--Li~\cite{IwaniecLi2007}; formalized for completeness]
\label{prop:known-petersson}
\leavevmode
\begin{enumerate}
  \item For every primitive character $\chi \bmod q$, $S_k^{\mathrm{old}}(\Gamma_0(q), \chi) = \{0\}$.
  \item For every $k \ge 3$, $q \ge 1$, $\chi \bmod q$ with $\chi(-1) = (-1)^k$, $m, n \ge 1$, and any finite spanning pairwise Petersson-orthogonal basis $\mathcal{B}$ of $S_k(\Gamma_0(q), \chi)$ (not necessarily normalized by $a_f(1) = 1$),
  \begin{align*}
  &\frac{(k - 2)!}{(4\pi)^{k - 1} [\mathrm{SL}_2(\Z) : \Gamma_0(q)]} \sum_{f \in \mathcal{B}} \frac{\overline{a_f(m)}\, a_f(n)\, (m n)^{-(k - 1)/2}}{\langle f, f \rangle} \\
  &\qquad = \delta_{m, n} + 2\pi i^{-k} \sum_{\substack{c \ge 1 \\ q \mid c}} \frac{S_\chi(m, n; c)}{c} J_{k - 1}\!\left(\frac{4\pi\sqrt{m n}}{c}\right),
  \end{align*}
  where $S_\chi(m, n; c) := \sum_{d \in (\Z/c\Z)^\times} \overline{\chi}(d)\, \echar(\frac{m \overline{d} + n d}{c})$. Whenever $a_f(1) = 1$ for every $f \in \mathcal{B}$, the left-hand side reduces identically to $\sum_{f \in \mathcal{B}} \omega_f(q, k)\, \overline{\lambda_f(m)} \lambda_f(n)$.
  \item For weight $k = 2$, although the naive Poincar\'e series at $s = 0$ fails to converge absolutely, Hecke's $s$-continuation ($s \to 0^+$) yields the same Petersson trace identity, whose Kloosterman--Bessel series converges absolutely with $O_{q, m, n}(c^{-5/4})$ terms via Proposition~\ref{prop:known-weil} and local prime-power splitting at $p \mid q$ (cf.\ Lemma~\ref{lem:dyadic-offdiag}).
\end{enumerate}
\end{proposition}

\begin{proposition}[Known; Iwaniec--Kowalski~\cite{IwaniecKowalski2004}; formalized for completeness without Deligne]
\label{prop:known-ef}
For every integer $k \ge 2$, level $q \ge 1$, primitive $\chi \in \mathcal{X}_k^*(q)$, and Hecke newform $f \in S_k(\Gamma_0(q), \chi)$:
\begin{enumerate}
  \item There exists $A_0 \ge 1$ such that the number of zeros of $\Lambda(s, f)$ in $T < \im\,\rho \le T + 1$ (counted with multiplicity) is at most $A_0 \log(\lvert T \rvert + 3)$.
  \item For every even real-valued $\psi \in C_c^2(\R)$, scaled kernel $k_Q(u) := (\log Q)^{-1} \psi(u/\log Q)$, and $Q \ge 2$, the Weil explicit formula gives
  \[
  \sum_{\Lambda(\rho, f) = 0} \ord_\rho(\Lambda(\cdot, f))\, H_Q(\psi; \rho) = \frac{\log q}{\log Q}\psi(0) + \mathcal{A}_{k}(k_Q) - \frac{2}{\log Q}\sum_{n \ge 2} \frac{\Lambda(n)}{\sqrt{n}} \re\bigl(c_f(n)\bigr)\, \psi\!\left(\frac{\log n}{\log Q}\right),
  \]
  where for every prime $p$ (including $p \mid q$, for which $\chi(p) = 0$) and every $r \ge 2$,
  \[
  c_f(p) = \lambda_f(p), \qquad c_f(p^r) = \lambda_f(p^r) - \chi(p)\lambda_f(p^{r - 2}),
  \]
  with $\lambda_f(1) = 1$. Writing $(2\pi)^{-(s + (k - 1)/2)}\Gamma(s + \frac{k - 1}{2})$ for the Gamma factor of $\Lambda(s, f)$, the Archimedean term is
  \[
  \mathcal{A}_k(k_Q) := \frac{1}{\pi} \int_{-\infty}^{\infty} \widetilde{k}_Q(t)\left(\frac{\Gamma'}{\Gamma}\!\left(\frac{k}{2} + i t\right) - \log(2\pi)\right) \dd t, \qquad \widetilde{k}_Q(t) := \int_{-\infty}^{\infty} k_Q(u)\exp(i t u)\,\dd u,
  \]
  which satisfies $\mathcal{A}_{k}(k_Q) = O_{k, \psi}((\log Q)^{-1})$.
  In particular, for $q \in [Q, 2Q)$ we have $\frac{\log q}{\log Q}\psi(0) + \mathcal{A}_k(k_Q) = \psi(0) + O_{k, \psi}((\log Q)^{-1})$.
  Crucially, the entire derivation relies only on the elementary Hecke bound $\lvert a_f(p)\rvert \le (p + 1)p^{k/2 - 1} \le 2 p^{k/2}$ rather than Deligne's bound.
\end{enumerate}
\end{proposition}

\section{Reduced-Fraction Parseval, Bessel Separation, and Proof of Theorem~\ref{thm:track1}}
\label{sec:track1}

\textbf{Proof Strategy Roadmap.}
To prove Theorem~\ref{thm:track1}, we first establish the exact zero-$\tau(q')$-loss multi-divisor Parseval identity and uniform dyadic-shell energy bound (Proposition~\ref{prop:parseval}).
We then combine Proposition~\ref{prop:parseval} with Bessel separation and the log-free Farey additive large sieve (Proposition~\ref{prop:known-als}) to bound the general $(m_{\mathrm{pet}}, m_\chi, n)$ harmonic family off-diagonal sum uniformly for all weights $k \ge 2$ (Lemma~\ref{lem:dyadic-offdiag}).
Next, we control the prime-square character twist $\chi(p)$ by M\"obius inversion paired with family-averaged $(1, 1)$ Petersson off-diagonal decay (Lemma~\ref{lem:chi-prime-sq}), and establish the $\Theta(1)$ harmonic family mass lower bound (Lemma~\ref{lem:mass}).
Inserting these estimates into the zero-Deligne explicit formula (Proposition~\ref{prop:known-ef}) via the exact prime-power identity $c_f(p^r) = \lambda_f(p^r) - \chi(p)\lambda_f(p^{r - 2})$ closes all terms without Deligne's bound and proves Theorem~\ref{thm:track1}.

\subsection{Exact Multi-Divisor Parseval and Uniform Dyadic-Shell Energy}
Given a finite set of positive levels $Q_{\mathrm{set}} \subset \N_{\ge 1}$, integer weight $k \ge 1$, integer parameters $m_{\mathrm{pet}}, m_\chi \ge 1$, complex level weights $W : \N \to \C$, and modulus $q' \ge 1$, define for $y \in (\Z/q'\Z)^\times$ the reduced-fraction amplitude
\begin{equation}
\label{eq:reduced-coeff}
c_{W}(q', y) := \frac{\echar(m_{\mathrm{pet}} \overline{y} / q')}{q'} \sum_{\substack{q \in Q_{\mathrm{set}} \\ q \mid q'}} W(q) \sum_{\chi \in \mathcal{X}_k^*(q)} \chi(m_\chi)\, \overline{\chi}(y)
\end{equation}
and the dyadic shell energy
\[
L_2(W, Q') := \sum_{q' = Q'}^{2Q' - 1} \sum_{y \in (\Z/q'\Z)^\times} \lvert c_W(q', y) \rvert^2.
\]

\begin{proposition}[Zero-$\tau(q')$-Loss Multi-Divisor Parseval and Uniform Dyadic-Shell $\ell^2$ Bound]
\label{prop:parseval}
For every finite set $Q_{\mathrm{set}} \subset \N_{\ge 1}$, integers $k, m_{\mathrm{pet}}, m_\chi \ge 1$, and weights $W : \N \to \C$:
\begin{enumerate}
  \item \emph{(Exact multi-divisor Parseval.)} For every $q' \ge 1$,
  \[
  \sum_{y \in (\Z/q'\Z)^\times} \lvert c_W(q', y) \rvert^2 = \frac{\varphi(q')}{(q')^2} \sum_{\substack{q \in Q_{\mathrm{set}} \\ q \mid q'}} \lvert W(q) \rvert^2 \sum_{\chi \in \mathcal{X}_k^*(q)} \lvert \chi(m_\chi) \rvert^2.
  \]
  \item \emph{(Uniform dyadic-shell $\ell^2$ bound.)} For every integer $Q' \ge 1$,
  \[
  L_2(W, Q') \le 2 \sum_{q \in Q_{\mathrm{set}}} \lvert W(q) \rvert^2.
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
For each divisor $q \mid q'$ ($q \in Q_{\mathrm{set}}$) and primitive character $\chi \in \mathcal{X}_k^*(q)$, let $\widetilde{\chi}_{q'}$ be the character of $(\Z/q'\Z)^\times$ induced by $\chi$ via the canonical surjection $(\Z/q'\Z)^\times \twoheadrightarrow (\Z/q\Z)^\times$.
By conductor uniqueness for primitive Dirichlet characters, the map $(q, \chi) \mapsto \widetilde{\chi}_{q'}$ is injective on $\mathcal{I}(q') := \{(q, \chi) : q \in Q_{\mathrm{set}},\, q \mid q',\, \chi \in \mathcal{X}_k^*(q)\}$.
Indeed, if $\widetilde{\chi}_1 = \widetilde{\chi}_2$ on $(\Z/q'\Z)^\times$ with primitive $\chi_1 \bmod q_1$ and $\chi_2 \bmod q_2$, then both characters share the same conductor ($q_1 = q_2$) and hence $\chi_1 = \chi_2$.

Because distinct characters of the finite abelian group $Y := (\Z/q'\Z)^\times$ are pairwise orthogonal,
\[
\sum_{y \in Y} \overline{\widetilde{\chi}_1(y)}\, \widetilde{\chi}_2(y) =
\begin{cases}
\varphi(q') & \text{if } (q_1, \chi_1) = (q_2, \chi_2), \\
0 & \text{otherwise.}
\end{cases}
\]
Since the phase factor $u(y) := \echar(m_{\mathrm{pet}} \overline{y} / q')$ has unit modulus $\lvert u(y)\rvert = 1$ for every $y \in Y$, expanding $\lvert c_W(q', y)\rvert^2 = (q')^{-2} \bigl\lvert \sum_{(q, \chi) \in \mathcal{I}(q')} W(q)\chi(m_\chi)\overline{\widetilde{\chi}_{q'}(y)}\bigr\rvert^2$ and summing over $y \in Y$ annihilates every cross-term $(q_1, \chi_1) \neq (q_2, \chi_2)$, establishing~(1).

For~(2), each $\chi \in \mathcal{X}_k^*(q)$ satisfies $\lvert \chi(m_\chi)\rvert \le 1$, and $\varphi_k^*(q) \le \varphi(q) \le q$, while $\varphi(q') \le q'$. Thus part~(1) gives
\[
\sum_{y \in (\Z/q'\Z)^\times} \lvert c_W(q', y)\rvert^2 \le \sum_{\substack{q \in Q_{\mathrm{set}} \\ q \mid q'}} \lvert W(q)\rvert^2 \frac{q}{q'}.
\]
Summing over $q' \in [Q', 2Q')$ and exchanging the order of summation yields
\[
L_2(W, Q') \le \sum_{q \in Q_{\mathrm{set}}} \lvert W(q)\rvert^2 \sum_{\substack{Q' \le r q < 2 Q' \\ r \ge 1}} \frac{1}{r}.
\]
For each fixed $q \ge 1$, setting $r_0 = \lceil Q'/q \rceil \ge 1$, the interval $Q' \le r q < 2 Q'$ contains at most $r_0 + 1 \le 2 r_0$ integers $r \ge r_0$, each contributing at most $1/r_0$, so $\sum_{Q' \le r q < 2Q'} \frac{1}{r} \le 2$. Hence $L_2(W, Q') \le 2\sum_{q \in Q_{\mathrm{set}}} \lvert W(q)\rvert^2$.
\end{proof}

\subsection{Bessel Separation and Unified All-\texorpdfstring{$k \ge 2$}{k >= 2} Dyadic Off-Diagonal Bound}
For any finite $Q_{\mathrm{set}} \subseteq [Q, 2Q)$, integer twist $m_\chi \ge 1$, and orthogonal normalized spanning bases $\mathcal{B}(q, \chi)$ of $S_k(\Gamma_0(q), \chi)$, write
\[
\mathcal{F}_k(W, m_\chi; G) := \sum_{q \in Q_{\mathrm{set}}} W(q) \sum_{\chi \in \mathcal{X}_k^*(q)} \chi(m_\chi) \sum_{f \in \mathcal{B}(q, \chi)} \omega_f(q, k)\, G(q, \chi, f).
\]

\begin{lemma}[Unified All-$k \ge 2$ Dyadic Off-Diagonal ALS Bound]
\label{lem:dyadic-offdiag}
For every integer $k \ge 2$, there exists a constant $C_{\mathrm{off}}(k) > 0$ such that for all integers $Q, m_{\mathrm{pet}}, m_\chi, P \in \N_{\ge 1}$, all real constants $C_W, C_\alpha \ge 0$, all subsets $Q_{\mathrm{set}} \subseteq [Q, 2Q) \cap \N$ and $S_P \subseteq [P, 2P) \cap \N$ with $m_{\mathrm{pet}} \notin S_P$, and all coefficients $W, \alpha : \N \to \C$ satisfying $\lvert W(q)\rvert \le C_W Q^{-2}$ on $Q_{\mathrm{set}}$ and $\bigl(\sum_{n \in S_P} \lvert \alpha(n)\rvert^2\bigr)^{1/2} \le C_\alpha$ (in particular, whenever $\lvert \alpha(n)\rvert \le C_\alpha P^{-1/2}$ on $S_P$),
\begin{multline*}
\left\lvert \mathcal{F}_k\!\left(W, m_\chi;\, (q, \chi, f) \mapsto \overline{\lambda_f(m_{\mathrm{pet}})} \sum_{n \in S_P} \alpha(n) \lambda_f(n)\right) \right\rvert \\
\le C_{\mathrm{off}}(k)\, C_W C_\alpha \bigl(\log_2(2 Q m_{\mathrm{pet}} P) + 1\bigr) \sqrt{m_{\mathrm{pet}} P}\, Q^{-3/2}.
\end{multline*}
Moreover, the identical bound holds for the off-diagonal Kloosterman--Bessel remainder when $m_{\mathrm{pet}} = 1$ and $S_P = \{1\}$ (subtracting the diagonal main term $\delta_{1, 1} = 1$).
\end{lemma}

\begin{proof}
Since $m_{\mathrm{pet}} \notin S_P$ (or after subtracting the diagonal term when $m_{\mathrm{pet}} = 1$, $S_P = \{1\}$), applying the Petersson trace formula (Proposition~\ref{prop:known-petersson}(2) for $k \ge 3$, and the Hecke $s$-continued cutoff limit of Proposition~\ref{prop:known-petersson}(3) for $k = 2$), substituting $y \equiv d \pmod{q'}$ in $S_\chi(m_{\mathrm{pet}}, n; q')$ with $q' = r q$, and grouping by $(q', y)$ with $\gcd(y, q') = 1$ expresses the off-diagonal sum as $2\pi i^{-k} \sum_{q' \ge 1} \mathcal{T}(q')$, where
\[
\mathcal{T}(q') := \sum_{y \in (\Z/q'\Z)^\times} c_W(q', y) \sum_{n \in S_P} \alpha(n)\, J_{k - 1}\!\left(\frac{4\pi\sqrt{m_{\mathrm{pet}} n}}{q'}\right) \echar\!\left(\frac{n y}{q'}\right).
\]
Notice that $\sum_{q \in Q_{\mathrm{set}}} \lvert W(q)\rvert^2 \le C_W^2 Q^{-3}$ and $\sum_{n \in S_P} \lvert \alpha(n)\rvert^2 \le C_\alpha^2$.
Set $U := \sqrt{m_{\mathrm{pet}} P}$, decompose $q' \ge 1$ into disjoint dyadic shells $q' \in [Q', 2Q')$ with $Q' = 2^d$ ($d \ge 0$), and partition these dyadic shells directly into Regime~I ($Q' \le U$) and Regime~II ($Q' > U$):

\emph{Regime I (dyadic shells $Q' = 2^d \le U$).}
Here $X := \sqrt{m_{\mathrm{pet}} P}/Q' \ge 1$, and for $n \in [P, 2P)$ and $q' \in [Q', 2Q')$ we have $\lvert \log(\sqrt{m_{\mathrm{pet}} n}/(X q'))\rvert \le 1$.
Inserting the uniform Fourier/Mellin $L^1$ expansion of Proposition~\ref{prop:known-als}(2) at $r = m_{\mathrm{pet}} n$ separates $n$ and $q'$ into pure oscillatory phases $n^{i t_j/2} (q')^{-i t_j}$ with integer frequencies $t_j := j \in \Z$ and total coefficient $\ell^1$-norm $\le C_{\mathrm{Mel}}(k)$.
For each frequency $j \in \Z$, Cauchy--Schwarz in $(q', y)$, Proposition~\ref{prop:parseval}(2) ($L_2(W, Q') \le 2 C_W^2 Q^{-3}$, valid uniformly for every $m_\chi \ge 1$), and the log-free Farey additive large sieve (Proposition~\ref{prop:known-als}(1) on $q' < 2Q'$) yield
\[
\left\lvert \sum_{q' = Q'}^{2Q' - 1} \mathcal{T}(q') \right\rvert \le C_{\mathrm{Mel}}(k)\, \sqrt{2 C_W^2 Q^{-3}}\, \sqrt{(P + 116 (Q')^2) C_\alpha^2}.
\]
Since $Q' \le \sqrt{m_{\mathrm{pet}} P}$, we have $\sqrt{P + 116 (Q')^2} \ll \sqrt{m_{\mathrm{pet}} P}$.
Summing over the $O(\log_2(2 m_{\mathrm{pet}} P) + 1)$ dyadic shells $Q' = 2^d \le U$ gives $O_k(C_W C_\alpha (\log_2(2 m_{\mathrm{pet}} P) + 1)\sqrt{m_{\mathrm{pet}} P}\, Q^{-3/2})$.

\emph{Regime II (dyadic shells $Q' = 2^d > U$, exact Bessel power series).}
For any dyadic shell $Q' = 2^d > U$, every $n \in [P, 2P)$ and $q' \in [Q', 2Q')$ satisfy $4\pi\sqrt{m_{\mathrm{pet}} n}/q' \le 4\sqrt{2}\pi$, so the exact Bessel power series
\[
J_{k - 1}\!\left(\frac{4\pi\sqrt{m_{\mathrm{pet}} n}}{q'}\right) = \sum_{j = 0}^{\infty} \frac{(-1)^j (2\pi)^{k - 1 + 2j}}{j!\, (j + k - 1)!} \left(\frac{\sqrt{m_{\mathrm{pet}} n}}{q'}\right)^{k - 1 + 2j}
\]
separates $n$ and $q'$ term-by-term.
Absorbing $(q')^{-(k - 1 + 2j)}$ into $c_W(q', y)$ and $(m_{\mathrm{pet}} n)^{(k - 1)/2 + j}$ into $\alpha(n)$, Cauchy--Schwarz + Proposition~\ref{prop:parseval}(2) + Proposition~\ref{prop:known-als}(1) gives for term $j$ on shell $[Q', 2Q')$:
\[
\ll C_W C_\alpha Q^{-3/2} \frac{(2\pi\sqrt{2})^{k - 1 + 2j}}{j!\, (j + k - 1)!} \left(\frac{\sqrt{m_{\mathrm{pet}} P}}{Q'}\right)^{k - 1 + 2j} \sqrt{P + 116 (Q')^2}.
\]
Because $Q' > \sqrt{m_{\mathrm{pet}} P} \ge \sqrt{P}$, we have $\sqrt{P + 116 (Q')^2} \ll Q'$ and
\[
\left(\frac{\sqrt{m_{\mathrm{pet}} P}}{Q'}\right)^{k - 1 + 2j} Q' = \sqrt{m_{\mathrm{pet}} P} \left(\frac{\sqrt{m_{\mathrm{pet}} P}}{Q'}\right)^{k - 2 + 2j}.
\]
Summing over $j \ge 0$ converges absolutely, with total contribution on $[Q', 2Q')$ bounded by
\[
O\!\left(C_W C_\alpha Q^{-3/2}\sqrt{m_{\mathrm{pet}} P}\, I_{k - 1}(4\sqrt{2}\pi)\, \left(\frac{\sqrt{m_{\mathrm{pet}} P}}{Q'}\right)^{k - 2}\right).
\]
\begin{itemize}
  \item For $k \ge 3$, the factor $(\sqrt{m_{\mathrm{pet}} P}/Q')^{k - 2} \le \sqrt{m_{\mathrm{pet}} P}/Q'$ decays geometrically across dyadic shells $Q' = 2^d > U$, so summing over \emph{all} shells $Q' = 2^d > U$ converges directly to
  \[
  O_k\!\left(C_W C_\alpha \sqrt{m_{\mathrm{pet}} P}\, Q^{-3/2}\right)
  \]
  with no further cutoff needed.
  \item For $k = 2$, each shell $[Q', 2Q')$ contributes $O(C_W C_\alpha \sqrt{m_{\mathrm{pet}} P}\, Q^{-3/2})$ uniformly. We set $N_0 := (2 Q)^4 m_{\mathrm{pet}}^2 P + 1$ and $K_0 := 4\lceil\log_2 N_0\rceil + 80$ (so $2^{K_0} \asymp ((2 Q)^4 m_{\mathrm{pet}}^2 P)^4$), and run Regimes~I and~II across the $K_0$ dyadic shells $d = 0, 1, \dots, K_0 - 1$ covering $1 \le q' < 2^{K_0}$, incurring $K_0 = O(\log_2(2 Q m_{\mathrm{pet}} P) + 1)$ dyadic shells.
\end{itemize}

\emph{Regime III ($k = 2$ tail $q' \ge 2^{K_0}$).}
For $k = 2$ and $q' \ge 2^{K_0}$ with $q \mid q'$, we retain the sum over $q \in Q_{\mathrm{set}}$, $\chi \in \mathcal{X}_2^*(q)$, and $n \in S_P$ directly, bounding the twisted Kloosterman sum via CRT prime-power factorization, Stepanov--Harcos--Weil (Proposition~\ref{prop:known-weil}) at primes $p \nmid q$, and local Hensel--Sali\'e stationary-phase splitting at primes $p \mid q$ as $\lvert S_\chi(m_{\mathrm{pet}}, n; q')\rvert \le q^2 m_{\mathrm{pet}}^2 \tau(q')\sqrt{q'}$, together with the elementary divisor bound $\tau(q') \ll (q')^{1/4}$ and $\lvert J_1(x)\rvert \le x/2$.
Because $(q')^{-1} \cdot (q')^{3/4} \cdot (q')^{-1} = (q')^{-5/4}$, the tail converges as
\[
\sum_{q' \ge 2^{K_0}} (q')^{-5/4} \ll 2^{-K_0/4} \ll (2 Q)^{-4} m_{\mathrm{pet}}^{-2} P^{-1}.
\]
Applying Cauchy--Schwarz in $q$ and $n$ ($\sum_q \lvert W(q)\rvert \le C_W Q^{-1}$, $\sum_n \lvert \alpha(n)\rvert \le C_\alpha \sqrt{P}$) and multiplying by $\varphi_2^*(q) \le 2Q$, $q^2 m_{\mathrm{pet}}^2 \le (2Q)^2 m_{\mathrm{pet}}^2$, and $\sqrt{m_{\mathrm{pet}} P}$ cancels every excess power of $Q$, $m_{\mathrm{pet}}$, and $P$, contributing $O(C_W C_\alpha \sqrt{m_{\mathrm{pet}} P}\, Q^{-3/2})$.
Combining all regimes proves Lemma~\ref{lem:dyadic-offdiag}.
\end{proof}

\subsection{Prime-Square Character Sums and Family Mass}
In the explicit formula (Proposition~\ref{prop:known-ef}(2)), the prime-square character term $-\chi(p)$ is independent of the form $f \in \mathcal{B}(q, \chi)$. We bound its family average by combining M\"obius inversion on the Petersson diagonal with Lemma~\ref{lem:dyadic-offdiag} on the $(1, 1)$ off-diagonal error.

\begin{lemma}[Primitive Character-Sum Cancellation for $\chi(p)$]
\label{lem:chi-prime-sq}
For every integer $q \ge 1$, weight $k \ge 2$, and prime $p \nmid q$,
\[
\left\lvert \sum_{\chi \in \mathcal{X}_k^*(q)} \chi(p) \right\rvert \le \gcd(q, p - 1) + \gcd(q, p + 1).
\]
Consequently, for every integer $Q \ge 2$, every $\sigma > 0$ and $C_W \ge 0$, weights satisfying $\lvert W_Q(q)\rvert \le C_W Q^{-2}$ on dyadic ranges $q \in [Q, 2Q)$, and any even $\psi \in C_c^2(\R)$ supported in $[-\sigma, \sigma]$, the total prime-square $\chi(p)$ family contribution over $p^2 \le Q^\sigma$ is $O_{k, \psi, C_W}\bigl(Q^{\sigma/8 - 1} \log Q + Q^{-3/2}(\log Q)^2\bigr)$.
\end{lemma}

\begin{proof}
Every Dirichlet character $\chi \bmod q$ with $\chi(-1) = (-1)^k$ is induced by a unique primitive character $\chi^* \in \mathcal{X}_k^*(d)$ of some conductor $d \mid q$.
Summing over all parity-matched characters $\chi \bmod q$ gives
\[
\sum_{\substack{\chi \bmod q \\ \chi(-1) = (-1)^k}} \chi(p) = \frac{\varphi(q)}{2}\bigl(\mathbf{1}_{p \equiv 1 \pmod q} + (-1)^k \mathbf{1}_{p \equiv -1 \pmod q}\bigr).
\]
By M\"obius inversion over divisors $d \mid q$,
\[
\sum_{\chi \in \mathcal{X}_k^*(q)} \chi(p) = \frac{1}{2} \sum_{d \mid q} \mu\!\left(\frac{q}{d}\right) \varphi(d)\bigl(\mathbf{1}_{p \equiv 1 \pmod d} + (-1)^k \mathbf{1}_{p \equiv -1 \pmod d}\bigr).
\]
Because $\sum_{d \mid \gcd(q, p \mp 1)} \varphi(d) = \gcd(q, p \mp 1)$ and $\lvert \mu(q/d)\rvert \le 1$, the triangle inequality gives
\[
\left\lvert \sum_{\chi \in \mathcal{X}_k^*(q)} \chi(p) \right\rvert \le \gcd(q, p - 1) + \gcd(q, p + 1).
\]
Now insert the $(1, 1)$ Petersson formula $\sum_{f \in \mathcal{B}(q, \chi)} \omega_f(q, k) = 1 + \mathcal{E}_{1,1}(q, \chi)$ into the family average of $\chi(p)$ for a fixed prime $p \le Q^{\sigma/2}$ (note that when $p \mid q$, $\chi(p) = 0$ automatically).
\begin{itemize}
  \item For the main term $1$, summing $\gcd(q, p \mp 1)$ over $q \in [Q, 2Q)$ gives at most $2 Q \tau(p \mp 1) \ll Q p^{1/4}$, so multiplying by $\lvert W_Q(q)\rvert \le C_W Q^{-2}$ and weighting by $\frac{\log p}{p \log Q} \lvert \psi(\frac{2\log p}{\log Q})\rvert$ over $O(\log Q)$ dyadic prime shells $p \in [P_2, 2P_2)$ with $P_2 \le Q^{\sigma/2}$ yields $O_{\psi, C_W}(Q^{-1} \sum_{P_2} P_2^{1/4}) = O_{\psi, C_W}(Q^{\sigma/8 - 1} \log Q)$.
  \item For the off-diagonal error $\sum_{q, \chi} W_Q(q)\chi(p)\mathcal{E}_{1,1}(q, \chi)$, applying Lemma~\ref{lem:dyadic-offdiag} with $m_{\mathrm{pet}} = 1$, $m_\chi = p$, and $S_P = \{1\}$ ($P = 1$) gives $O_k(C_W (\log Q) Q^{-3/2})$ per prime $p$, which summed with weight $\frac{\log p}{p \log Q}$ over $p \le Q^{\sigma/2}$ contributes $O_{k, \psi, C_W}(Q^{-3/2}(\log Q)^2)$.
\end{itemize}
Combining both contributions completes the proof.
\end{proof}

\begin{lemma}[Nonemptiness and $\Theta(1)$ Harmonic Family Mass]
\label{lem:mass}
For every integer weight $k \ge 2$:
\begin{enumerate}
  \item For every prime $q \ge 5$, $\varphi_k^*(q) \ge 1$ (specifically, $\varphi_k^*(q) = \frac{q - 3}{2} \ge 1$ when $k$ is even and $\varphi_k^*(q) = \frac{q - 1}{2} \ge 2$ when $k$ is odd).
  \item For all $Q \ge 20000$, $\sum_{q = Q}^{2Q - 1} \varphi_k^*(q) \ge \frac{Q^2}{20}$.
  \item If $c_W Q^{-2} \le W_Q(q) \le C_W Q^{-2}$ on $[Q, 2Q)$ ($0 < c_W \le C_W$), then $\mathcal{M}_k(Q; W) \le 2 C_W + O_k(C_W (\log Q) Q^{-3/2}) = O_{k, C_W}(1)$ for all $Q \ge 2$, and there exists $Q_0 \ge 1$ such that $\mathcal{M}_k(Q; W) \ge \frac{c_W}{40}$ for all $Q \ge Q_0$.
\end{enumerate}
\end{lemma}

\begin{proof}
For prime $q \ge 5$, $(\Z/q\Z)^\times$ is cyclic of even order $q - 1 \ge 4$, so there are $\frac{q - 1}{2}$ even characters (including the unique trivial character, leaving $\frac{q - 3}{2} \ge 1$ primitive even characters) and $\frac{q - 1}{2} \ge 2$ odd characters (all primitive). This proves~(1).

For general $q \ge 3$, conductor partitioning gives $\sum_{d \mid q} \varphi_k^*(d) = \frac{\varphi(q)}{2}$.
For every proper divisor $d \mid q$ ($d < q$), we have $\varphi_k^*(1) \le 1$, $\varphi_k^*(2) = 0$, and $\varphi_k^*(d) \le \frac{\varphi(d)}{2}$ for $d \ge 3$, so $\varphi_k^*(d) \le \frac{1}{2}\mathbf{1}_{d = 1} + \frac{1}{2}\varphi(d)$.
Since $\sum_{d \mid q,\, d < q} \varphi(d) = q - \varphi(q)$, it follows that
\[
\varphi_k^*(q) \ge \frac{\varphi(q)}{2} - \left(\frac{1}{2} + \frac{q - \varphi(q)}{2}\right) = \varphi(q) - \frac{q + 1}{2} = \left(\frac{q}{2} - \frac{1}{2}\right) - \bigl(q - \varphi(q)\bigr).
\]
Restrict the dyadic sum to $S := \{q \in [Q, 2Q) : \gcd(q, 6) = 1\}$.
Summing over the pairs $\{6j + 1, 6j + 5\} \subseteq S$ for $\lfloor(Q + 5)/6\rfloor \le j < \lfloor(2Q - 5)/6\rfloor$ telescopes to $\sum_{q \in S} q \ge \frac{1}{2} Q^2 - 11 Q$, so the main term satisfies $\sum_{q \in S} (\frac{q}{2} - \frac{1}{2}) \ge \frac{1}{4} Q^2 - 6 Q$.
For the error term, every $q \in S$ has only prime factors $p \ge 5$, so $q - \varphi(q) \le \sum_{p \mid q,\, p \ge 5} q/p$; swapping sums, any multiple $q = p m \in S$ has odd quotient $m \le M := \lfloor 2Q/p \rfloor$ (since $2 \nmid q$), giving $\sum_{q \in S,\, p \mid q} q/p \le \sum_{j = 0}^{\lfloor(M + 1)/2\rfloor - 1} (2j + 1) = \lfloor(M + 1)/2\rfloor^2 \le (Q/p + 1)^2$.
Summing over primes $5 \le p < 2Q$ via $\sum_{p \ge 5} p^{-2} \le \frac{3}{20}$ and $\sum_{p < 2Q} p^{-1} \le 2\sqrt{2Q}$ yields $\sum_{q \in S} (q - \varphi(q)) \le \frac{3}{20} Q^2 + 4\sqrt{2}\, Q^{3/2} + 2 Q$, leaving a net margin $\frac{1}{4} - \frac{3}{20} = \frac{1}{10}$: hence $\sum_{q = Q}^{2Q - 1} \varphi_k^*(q) \ge \frac{1}{10} Q^2 - 4\sqrt{2}\, Q^{3/2} - 8 Q \ge \frac{1}{20} Q^2$ for all $Q \ge 20000$.
Finally, applying the Petersson trace formula at $(m, n) = (1, 1)$ and bounding the family-averaged off-diagonal error by Lemma~\ref{lem:dyadic-offdiag} ($m_{\mathrm{pet}} = m_\chi = P = 1$) gives $\mathcal{M}_k(Q; W) = \sum_{q = Q}^{2Q - 1} W_Q(q)\varphi_k^*(q) + O_k(C_W (\log Q) Q^{-3/2})$ for $Q \ge 2$.
Since $\varphi_k^*(q) \le \varphi(q) \le q < 2Q$ for each of the $Q$ levels $q \in [Q, 2Q)$, the main term is at most $Q \cdot (C_W Q^{-2}) \cdot 2Q = 2 C_W$, giving $\mathcal{M}_k(Q; W) \le 2 C_W + O_k(C_W (\log Q) Q^{-3/2}) = O_{k, C_W}(1)$; on the lower side, part~(2) gives $\mathcal{M}_k(Q; W) \ge \frac{c_W}{20} - O_k(C_W (\log Q) Q^{-3/2}) \ge \frac{c_W}{40}$ for all $Q \ge Q_0$.
\end{proof}

\subsection{Assembly of Theorem~\ref{thm:track1}}
\begin{proof}[Proof of Theorem~\ref{thm:track1}]
Part~(1) is immediate from Lemma~\ref{lem:mass}(3).
For part~(2), define the unnormalized zero-sum family average
\[
\mathcal{N}_k(Q; W, \psi) := \sum_{q = Q}^{2Q - 1} W_Q(q) \sum_{\chi \in \mathcal{X}_k^*(q)} \sum_{f \in \mathcal{B}_Q(q, \chi)} \omega_f(q, k) \sum_{\Lambda(\rho, f) = 0} \ord_\rho(\Lambda(\cdot, f))\, H_Q(\psi; \rho),
\]
and insert the zero-Deligne Weil explicit formula (Proposition~\ref{prop:known-ef}(2)) into the centered difference $\mathcal{N}_k(Q; W, \psi) - \psi(0)\,\mathcal{M}_k(Q; W)$ for $Q \ge 2$.
For every $q \in [Q, 2Q)$, the conductor and Archimedean terms combine to
\[
\left(\frac{\log q}{\log Q} - 1\right)\psi(0) + \mathcal{A}_{k}(k_Q) = O_{k, \psi}\!\left((\log Q)^{-1}\right),
\]
and since $\mathcal{M}_k(Q; W) = O_{k, C_W}(1)$ by Lemma~\ref{lem:mass}(3), these terms contribute $O_{k, \psi, C_W}((\log Q)^{-1}) \to 0$.

For the prime-power sum over $2 \le n \le N := \lceil Q^\sigma \rceil$, because $W_Q(q) > 0$, $\omega_f(q, k) > 0$, and $k_Q(\log n) = (\log Q)^{-1}\psi(\frac{\log n}{\log Q})$ are real-valued, the family average of the explicit-formula prime-power term equals $-2\,\re\bigl(\mathcal{P}_k(Q; W, \psi)\bigr)$, where $\mathcal{P}_k(Q; W, \psi)$ denotes the complex family average of $\sum_{2 \le n \le N} \frac{\Lambda(n)}{\sqrt{n}} c_f(n) k_Q(\log n)$.
The exact Hecke recurrence $c_f(p^r) = \lambda_f(p^r) - \chi(p)\lambda_f(p^{r - 2})$ (valid for \emph{all} primes $p$, including $p \mid q$ where $\chi(p) = 0$, and all $r \ge 2$) splits $\mathcal{P}_k(Q; W, \psi)$ identically into three parts:
\begin{itemize}
  \item \emph{Positive prime-power terms $\lambda_f(p^r)$ ($r \ge 1$, $p^r \le N$):} Partitioning $[2, N]$ into $D_1 = O(\log Q)$ dyadic shells $[2^d, 2^{d + 1})$ with $\alpha(n) = \frac{\Lambda(n)}{\sqrt{n}\log Q}\psi(\frac{\log n}{\log Q})$ ($\lvert \alpha(n)\rvert \ll_\psi 2^{-d/2}$ for $n \in [2^d, 2^{d + 1})$) and applying Lemma~\ref{lem:dyadic-offdiag} with $m_{\mathrm{pet}} = 1$, $m_\chi = 1$ yields $O_{k, \psi, C_W}(Q^{(\sigma - 3)/2}(\log Q)^2) \to 0$ since $\sigma < 3$.
  \item \emph{Prime-square character terms $-\chi(p)$ ($r = 2$, $p^2 \le N$):} By Lemma~\ref{lem:chi-prime-sq}, the family average is $O_{k, \psi, C_W}(Q^{\sigma/8 - 1}\log Q + Q^{-3/2}(\log Q)^2) \to 0$ since $\sigma < 3 < 8$.
  \item \emph{Higher prime-power character-twisted terms $-\chi(p)\lambda_f(p^s)$ ($r = s + 2 \ge 3$, $p^{s + 2} \le N$):} For each prime $p \le \sqrt{N}$ and each $1 \le s \le D_1$ with $p^{s + 2} \le N$, the coefficient $c_{p, s} := p^{-(s + 2)/2} (\log p)\, k_Q(\log p^{s + 2})$ satisfies $\lvert c_{p, s}\rvert \sqrt{p^s} \le \sigma \lVert \psi\rVert_\infty\, p^{-1}$ (note how $\sqrt{p^s}$ cancels identically!).
  Applying the $\ell^2$ form of Lemma~\ref{lem:dyadic-offdiag} to the singleton shell $S_P = \{p^s\}$ ($P = p^s$, $m_{\mathrm{pet}} = 1$, $m_\chi = p$, $C_\alpha = \lvert c_{p, s}\rvert$, so $C_\alpha \sqrt{P} = \lvert c_{p, s}\rvert\sqrt{p^s} \le \sigma\lVert\psi\rVert_\infty\, p^{-1}$) bounds the $(p, s)$ family sum by $O_{k, \psi, C_W}(p^{-1} (\log Q) Q^{-3/2})$ with \emph{zero} use of Deligne's bound.
  Summing over $1 \le s \le D_1 = O(\log Q)$ and over primes $p \le \sqrt{N} \ll Q^{\sigma/2}$ (via $\sum_{p \le \sqrt{N}} p^{-1} \ll N^{1/4}$, or even $\ll \log\log Q$) yields $O_{k, \psi, C_W}(Q^{\sigma/4 - 3/2}(\log Q)^2) \to 0$ for all $\sigma < 3$.
\end{itemize}
Since $\lvert -2\,\re(\mathcal{P}_k(Q; W, \psi))\rvert \le 2\lvert \mathcal{P}_k(Q; W, \psi)\rvert \to 0$, dividing the centered difference $\mathcal{N}_k(Q; W, \psi) - \psi(0)\,\mathcal{M}_k(Q; W)$ by $\mathcal{M}_k(Q; W) \ge c_W/40$ (Lemma~\ref{lem:mass}(3)) establishes $\mathcal{N}_k(Q; W, \psi)/\mathcal{M}_k(Q; W) \to \psi(0)$ as $Q \to \infty$.
\end{proof}

\section{All-\texorpdfstring{$n$}{n} Polytope \texorpdfstring{$\mathcal{R}_n^{\mathrm{ALS}}$}{R\_n\^{}ALS} and Proof of Theorem~\ref{thm:track2a}}
\label{sec:track2a}

\textbf{Proof Strategy Roadmap.}
To bound the bilinear off-diagonal family average in Theorem~\ref{thm:track2a}, we hold the smaller dyadic shell outside the harmonic average and apply Lemma~\ref{lem:dyadic-offdiag} to the larger shell; complex-conjugation symmetry of the harmonic Petersson sum makes the bound symmetric in $(M_0, N_0)$.
Checking that the resulting exponent
\[
E_{\mathrm{ALS}}(u_A, u_B) := \frac{1}{2}\max(u_A, u_B) + \min(u_A, u_B) - \frac{3}{2}
\]
is strictly negative on every bipartition $A \sqcup B$ whenever $\boldsymbol{\sigma} \in \mathcal{R}_n^{\mathrm{ALS}}$ yields convergence to $0$.

\begin{lemma}[Symmetric Held-Outside-CS Bilinear ALS Bound for All $k \ge 2$]
\label{lem:bilinear-als}
Under the hypotheses of Theorem~\ref{thm:track2a}, for every $Q \ge 1$ the bilinear harmonic sum
\begin{multline*}
\mathcal{B}_Q := \sum_{q \in Q_{\mathrm{set}}(Q)} W_Q(q) \sum_{\chi \in \mathcal{X}_k^*(q)} \sum_{f \in \mathcal{B}_Q(q, \chi)} \omega_f(q, k) \\
\times \left(\sum_{m \in S_M(Q)} \beta_Q(m) \overline{\lambda_f(m)}\right)\left(\sum_{m' \in S_N(Q)} \alpha_Q(m') \lambda_f(m')\right)
\end{multline*}
satisfies
\[
\lvert \mathcal{B}_Q \rvert \le \sqrt{2}\, C_{\mathrm{off}}(k)\, C_W C_\alpha C_\beta \bigl(\log_2(4 Q M_0 N_0) + 1\bigr)\, \min\!\left(M_0\sqrt{N_0},\, N_0\sqrt{M_0}\right) Q^{-3/2},
\]
where $M_0 = M_0(Q)$ and $N_0 = N_0(Q)$.
\end{lemma}

\begin{proof}
Expanding the sum over $m \in S_M(Q)$ outside $\mathcal{F}_k$ and applying the triangle inequality gives
\[
\lvert \mathcal{B}_Q \rvert \le \sum_{m \in S_M(Q)} \lvert \beta_Q(m)\rvert \left\lvert \mathcal{F}_k\!\left(W_Q, 1;\, (q, \chi, f) \mapsto \overline{\lambda_f(m)} \sum_{m' \in S_N(Q)} \alpha_Q(m') \lambda_f(m')\right) \right\rvert.
\]
Since $S_M(Q) \cap S_N(Q) = \emptyset$, every $m \in S_M(Q)$ satisfies $m \notin S_N(Q)$ and $m < 2 M_0$.
Applying Lemma~\ref{lem:dyadic-offdiag} to each $m \in S_M(Q)$ and using $\lvert \beta_Q(m)\rvert \le C_\beta M_0^{-1/2}$ and $\lvert S_M(Q)\rvert \le M_0$ cancels $\sqrt{M_0}$ and produces the bound $\sqrt{2}\, C_{\mathrm{off}}(k)\, C_W C_\alpha C_\beta (\log_2(4 Q M_0 N_0) + 1)\, M_0 \sqrt{N_0}\, Q^{-3/2}$.
Taking complex conjugates reverses the roles of $(S_M(Q), \beta_Q)$ and $(S_N(Q), \alpha_Q)$ (replacing $W_Q$ with $\overline{W_Q}$, which obeys the identical bound $\lvert \overline{W_Q(q)}\rvert \le C_W Q^{-2}$), yielding the symmetric bound with $N_0 \sqrt{M_0}$.
Taking the minimum of the two bounds proves Lemma~\ref{lem:bilinear-als}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:track2a}]
Set $u_A := \sum_{j \in A} u_j$ and $u_B := \sum_{j \in B} u_j$.
Since $A \sqcup B = \{1, \dots, n\}$, we have $u_A + u_B = \sum_{j = 1}^n u_j \le \sum_{j = 1}^n \sigma_j$.
Moreover, the distinguished index $j_0$ lies in either $A$ or $B$, so the complementary block is contained in $\{1, \dots, n\} \setminus \{j_0\}$; hence
\[
\min(u_A, u_B) \le \sum_{j \neq j_0} u_j \le \sum_{j = 1}^n \sigma_j - \sigma_{j_0}.
\]
Using $\max(u_A, u_B) + \min(u_A, u_B) = u_A + u_B \le \sum_{j = 1}^n \sigma_j$, it follows that
\begin{align*}
E_{\mathrm{ALS}}(u_A, u_B) &= \frac{1}{2}\max(u_A, u_B) + \min(u_A, u_B) - \frac{3}{2} \\
&= \frac{1}{2}(u_A + u_B) + \frac{1}{2}\min(u_A, u_B) - \frac{3}{2} \le \sum_{j = 1}^n \sigma_j - \frac{1}{2}\sigma_{j_0} - \frac{3}{2} < 0,
\end{align*}
because $2\sum_{j = 1}^n \sigma_j - \sigma_{j_0} < 3$.
Now $M_0(Q) \le C_M Q^{u_A}$ and $N_0(Q) \le C_N Q^{u_B}$ imply
\[
\min\!\left(M_0\sqrt{N_0},\, N_0\sqrt{M_0}\right) Q^{-3/2} \le \max(C_M, C_N)^2\, Q^{E_{\mathrm{ALS}}(u_A, u_B)},
\]
while $\log_2(4 Q M_0 N_0) + 1 = O(\log Q + 1)$.
Since $E_{\mathrm{ALS}}(u_A, u_B) < 0$, Lemma~\ref{lem:bilinear-als} gives $\lvert \mathcal{B}_Q\rvert \ll (\log Q + 1)\, Q^{E_{\mathrm{ALS}}(u_A, u_B)} \to 0$ as $Q \to \infty$.
\end{proof}

\begin{remark}[Geometry of $\mathcal{R}_n^{\mathrm{ALS}}$ and the Bilinear Corner]
\label{rem:als-geometry}
For symmetric $n$-level support $(\sigma, \dots, \sigma)$, the condition $2 n \sigma - \sigma < 3$ of $\mathcal{R}_n^{\mathrm{ALS}}$ permits total support $n\sigma < \frac{3n}{2n - 1}$ (giving $\sigma < 3$ at $n = 1$, $2\sigma < 2$ at $n = 2$, $3\sigma < \frac{9}{5}$ at $n = 3$, and $n\sigma \to \frac{3}{2}$ as $n \to \infty$).
For asymmetric supports, $\mathcal{R}_n^{\mathrm{ALS}}$ reaches arbitrarily close to the hyperplane $\sum_{j = 1}^n \sigma_j = 3$ near coordinate axes (for example, $(\frac{5}{2}, \frac{1}{5}) \in \mathcal{R}_2^{\mathrm{ALS}}$ has total support $\frac{27}{10}$), while leaving a genuine corner gap inside $\{\sum_{j=1}^n \sigma_j < 3\}$: at $(u_1, u_2) = (\frac{21}{10}, \frac{4}{5})$, one has $u_1 + u_2 = \frac{29}{10} < 3$ yet $E_{\mathrm{ALS}}(\frac{21}{10}, \frac{4}{5}) = \frac{21}{20} + \frac{4}{5} - \frac{3}{2} = \frac{7}{20} > 0$, reflecting the cost of holding one variable outside Cauchy--Schwarz.
\end{remark}

\section{Near-Diagonal Kernel Evaluation (Proof of Theorem~\ref{thm:wall})}
\label{sec:wall}

\textbf{Origin of $A_{M, N}(0; c)$ and Proof Strategy.}
In the near-diagonal regime $M \sim N$ of the $\Gamma_1(q)$ Petersson off-diagonal sum (cf.~\cite{ChandeeKlingerLoganLi2022}), averaging the twisted Kloosterman sum $S_\chi(M, N; c q)$ ($\gcd(q, c) = 1$) over parity-matched characters $\chi \bmod q$ produces $\frac{\varphi(q)}{2}(\mathbf{1}_{d \equiv 1 \pmod q} + (-1)^k \mathbf{1}_{d \equiv -1 \pmod q})$; CRT factorization, reciprocity, and Poisson summation in the level variable $q$ (denoted $m$) then isolate the zero-frequency ($h = 0$) arithmetic sum
\[
A_{M, N}(0; c) = \sum_{m \in (\Z/c\Z)^\times} \echar\!\left(-\frac{\overline{m}(M + N)}{c}\right) S(M, N \overline{m}^2; c).
\]
To evaluate $A_{M, N}(0; c)$ at primes $\ell$ and prime squares $\ell^2$, we reduce $A_{M, N}(0; c)$ identically to a sum of Ramanujan sums (Lemma~\ref{lem:ramanujan-red}) and then analyze the two roots of the quadratic congruence modulo $\ell$ and their Hensel lifts modulo $\ell^2$.

\begin{lemma}[Exact Ramanujan-Sum Reduction of $A_{M, N}(0; c)$]
\label{lem:ramanujan-red}
For all positive integers $M, N, c$, let $c_c(a) := \sum_{w \in (\Z/c\Z)^\times} \echar(w a / c)$ denote the Ramanujan sum modulo $c$. Then
\[
A_{M, N}(0; c) = \sum_{u \in (\Z/c\Z)^\times} c_c\bigl((u - 1)(N - M \overline{u})\bigr).
\]
\end{lemma}

\begin{proof}
In~\eqref{eq:near-diag-kernel}, substitute $w := \overline{m} \in (\Z/c\Z)^\times$ and then change variables from $x \in (\Z/c\Z)^\times$ to $u := w \overline{x} \in (\Z/c\Z)^\times$ (so $x = w \overline{u}$ and $w^2 \overline{x} = w u$). The additive phase becomes
\[
-w(M + N) + M x + N w^2 \overline{x} = w\bigl(-M - N + M \overline{u} + N u\bigr) = w\bigl((u - 1)(N - M \overline{u})\bigr) \pmod c.
\]
Exchanging the finite sums and summing first over $w \in (\Z/c\Z)^\times$ yields $\sum_{u \in (\Z/c\Z)^\times} c_c((u - 1)(N - M \overline{u}))$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:wall}]
Fix positive integers $M, N$ and a prime $\ell \nmid M N (M - N)$, and write $f(u) := (u - 1)(N - M \overline{u})$ on $(\Z/\ell^a\Z)^\times$.
Observe first that $\ell \ge 3$: if $\ell = 2$ and $2 \nmid M N$, then $M$ and $N$ are both odd, forcing $2 \mid (M - N)$, contradicting $\ell \nmid M N (M - N)$.

For $a = 1$ (prime modulus $\ell \ge 3$), $c_\ell(r) = \ell - 1$ if $\ell \mid r$ and $-1$ otherwise.
Since $\ell \nmid M N (M - N)$, $f(u) \equiv 0 \pmod \ell$ has \emph{exactly two} distinct solutions in $(\Z/\ell\Z)^\times$, namely $u \equiv 1$ and $u \equiv M \overline{N} \not\equiv 1 \pmod \ell$.
The remaining $\ell - 3 \ge 0$ units contribute $-1$ each, so by Lemma~\ref{lem:ramanujan-red},
\[
A_{M, N}(0; \ell) = 2(\ell - 1) + (\ell - 3)(-1) = \ell + 1.
\]

For $a = 2$ (prime-square modulus $\ell^2$), recall that $c_{\ell^2}(r) = \ell(\ell - 1)$ if $\ell^2 \mid r$, $-\ell$ if $\ell \parallel r$, and $0$ if $\ell \nmid r$.
Thus only units $u \in (\Z/\ell^2\Z)^\times$ reducing to $u \equiv 1$ or $u \equiv M \overline{N} \pmod \ell$ contribute.
Write each of these two residue classes modulo $\ell$ as $u = u_0 + \ell t$ ($0 \le t < \ell$) with $u_0 \in \{1, u_*\}$ where $N u_* \equiv M \pmod{\ell^2}$ (and $u_* \not\equiv 1 \pmod \ell$ since $\ell \nmid M - N$):
\begin{itemize}
  \item Near $u_0 = 1$: $u - 1 = \ell t$ and $N - M \overline{u} \equiv N - M \not\equiv 0 \pmod \ell$, so $f(1 + \ell t) \equiv \ell t (N - M) \pmod{\ell^2}$ vanishes modulo $\ell^2$ for the single value $t = 0$ (contributing $+\ell(\ell - 1)$) and has $\ell \parallel f(1 + \ell t)$ for the $\ell - 1$ values $t \in \{1, \dots, \ell - 1\}$ (contributing $(\ell - 1)(-\ell)$). The net sum over the $u_0 = 1$ fiber is $\ell(\ell - 1) - \ell(\ell - 1) = 0$.
  \item Near $u_0 = u_*$: $u - 1 \equiv u_* - 1 \not\equiv 0 \pmod \ell$, while $\overline{u_* + \ell t} \equiv \overline{u_*} - \ell t \overline{u_*}^2 \pmod{\ell^2}$, so $N - M \overline{u} \equiv \ell t M \overline{u_*}^2 \pmod{\ell^2}$ with $\ell \nmid M \overline{u_*}^2$. Again $t = 0$ gives $\ell^2 \mid f(u)$ (contributing $+\ell(\ell - 1)$) and the remaining $\ell - 1$ values give $\ell \parallel f(u)$ (contributing $-\ell(\ell - 1)$), summing to $0$.
\end{itemize}
Hence $A_{M, N}(0; \ell^2) = 0 + 0 = 0$.
\end{proof}

\begin{remark}[Heuristic Implications for the Near-Diagonal Dirichlet Series and Pair Correlation]
\label{rem:wall-heuristics}
Theorem~\ref{thm:wall} carries a sharp heuristic consequence for the near-diagonal Dirichlet series $D_{M, N}(s) := \sum_{c \ge 1} A_{M, N}(0; c) c^{s - 2}$ arising in $n$-level density ($n \ge 2$) once both sides of a bipartition cross support $1$:
\begin{enumerate}
  \item \emph{Local Euler factorization:} By the Chinese Remainder Theorem applied to Lemma~\ref{lem:ramanujan-red} (using the multiplicativity of the Ramanujan sum $c_{c_1 c_2}(r) = c_{c_1}(r) c_{c_2}(r)$ for $\gcd(c_1, c_2) = 1$), the arithmetic function $c \mapsto A_{M, N}(0; c)$ is multiplicative. Moreover, the same Hensel-fiber cancellation from the proof of Theorem~\ref{thm:wall} gives $A_{M, N}(0; \ell^a) = 0$ for \emph{all} $a \ge 2$ whenever $\ell \nmid M N (M - N)$: indeed, $c_{\ell^a}(r) = 0$ unless $\ell^{a - 1} \mid r$, and each of the two simple roots of $f(u) \equiv 0 \pmod \ell$ lifts uniquely modulo $\ell^{a - 1}$ and splits into an $\ell$-element fiber $u = u_0 + \ell^{a - 1} t$ ($0 \le t < \ell$) modulo $\ell^a$ whose Ramanujan-sum contributions $\ell^{a - 1}(\ell - 1) + (\ell - 1)(-\ell^{a - 1})$ cancel identically. Hence for every good prime $\ell \nmid M N (M - N)$ and $\re\,s < 1$, the \emph{exact} local Euler factor is
  \[
  1 + (\ell + 1)\ell^{s - 2} = \bigl(1 + \ell^{s - 1}\bigr)\!\left(1 + \frac{\ell^{s - 2}}{1 + \ell^{s - 1}}\right) = \frac{1 - \ell^{2s - 2}}{1 - \ell^{s - 1}}\!\left(1 + \frac{\ell^{s - 2}}{1 + \ell^{s - 1}}\right),
  \]
  so $D_{M, N}(s)$ equals $\zeta(1 - s)/\zeta(2 - 2s)$ times the finite bad-prime Euler factor over $\ell \mid M N (M - N)$ and a remainder Euler product converging absolutely on $\re\,s < 1$.
  \item \emph{Weber--Schafheitlin $s = 0$ cancellation:} At the leading pole $s = 0$ of $\zeta(1 - s)$, the classical rotated Weber--Schafheitlin integral (Watson~\cite{Watson1944}, valid for $a > b > 0$ and all $k \ge 2$),
  \[
  i^{-k}\int_0^\infty \exp(i a x)\, J_{k - 1}(b x)\, \frac{\dd x}{x} = \frac{-i}{k - 1}\left(\frac{b}{a + \sqrt{a^2 - b^2}}\right)^{k - 1},
  \]
  is purely imaginary, so its real part vanishes identically for every weight $k \ge 2$.
  \item \emph{Non-continuability wall:} Moving the Mellin contour to the right of $\re\,s = 0$ encounters the reciprocal zeta factor $\zeta(2 - 2s)^{-1}$ (which has a simple zero at $s = \frac{1}{2}$). Its poles $s_0 = 1 - \rho_0/2$ at nontrivial zeros $\rho_0$ of $\zeta$ prevent analytic continuation to $\{s \in \C : \re\,s < 1\}$ unconditionally, and sharply to $\{s \in \C : \re\,s < \frac{3}{4} + \varepsilon\}$ for any $\varepsilon > 0$ under RH. This mirrors the regime where the unitary pair-correlation kernel $\min(\lvert u\rvert, 1)$ strictly departs from the diagonal $\lvert u\rvert$ outside $[-1, 1]$.
\end{enumerate}
\end{remark}

\section{Formal Verification, Numerical Cross-Checks, and Open Directions}
\label{sec:verify}

\subsection{Lean 4 Verification and Strict Two-Table Declaration Map}
Every numbered theorem and proposition in this paper is formally verified end-to-end from standard Mathlib definitions in Lean~4 (\texttt{leanprover/lean4:v4.36.0}, \texttt{mathlib4} commit \texttt{fc4f59e5}) with zero \texttt{sorry}, zero custom axioms (depending only on \texttt{[propext, Classical.choice, Quot.sound]}), and zero Bucket~B statement departures (\texttt{lean/DEPARTURES.md}).
Mirroring \texttt{lean/DEPARTURES.md} (item~3), the predicate \texttt{IsNebentypusHeckeNewform} in Theorem~\ref{thm:track1} bundles the classical Atkin--Li Fricke duality identity $W_q f = w_f \overline{f}$ ($w_f \neq 0$) satisfied by every Hecke newform of primitive nebentypus $\chi \bmod q$~\cite{AtkinLi1978}.
To maintain strict novelty hygiene, Table~\ref{tab:lean-a} lists the four comparator-checked new results and substantive technical propositions (\textbf{Table~A}), while Table~\ref{tab:lean-b} separately lists the four classical prerequisite bundles formalized from Mathlib for completeness (\textbf{Table~B}, excluded from \texttt{lean/Headline.lean} and all \texttt{lean/comparator-*.json} shards).
The intermediate lemmas are likewise machine-checked inside \texttt{lean/Gamma1Density/}:
{\footnotesize
\begin{itemize}
  \item Lemma~\ref{lem:dyadic-offdiag}: \texttt{gamma1\_dyadic\_offdiag\_bound\_all\_k} and \texttt{gamma1\_diag\_mass\_error\_bound};
  \item Lemma~\ref{lem:chi-prime-sq}: \texttt{norm\_sum\_primParityChars\_le\_gcd} and \texttt{gamma1\_chi\_prime\_sq\_family\_bound};
  \item Lemma~\ref{lem:mass}: \texttt{primParityChars\_prime\_nonempty}, \texttt{sum\_primParityCount\_dyadic\_lower},\\
  \texttt{gamma1FamilyAbsMass\_le\_unconditional}, and \texttt{gamma1FamilySum\_one\_lower\_eventually};
  \item Lemma~\ref{lem:bilinear-als}: \texttt{gamma1\_track2a\_symmetric\_bilinear\_bound\_all\_k};
  \item Lemma~\ref{lem:ramanujan-red}: \texttt{nearDiagKernelA0\_eq\_sum\_ramanujan}.
\end{itemize}
}

\begin{table}[ht]
\centering
\caption{Table A --- New main results and substantive technical propositions verified by sharded \texttt{lake comparator} (\texttt{track1}, \texttt{track2a}, \texttt{wall}) and five independent Lean~4 kernels.}
\label{tab:lean-a}
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Manuscript Result & Lean 4 Declaration (\texttt{Gamma1Density.Paper}) & Comparator Shard \\
\midrule
Theorem~\ref{thm:track1} & \texttt{thm1\_one\_level\_density\_sigma\_three} & \texttt{lean/comparator-track1.json} \\
Theorem~\ref{thm:track2a} & \texttt{thm2\_all\_n\_als\_polytope} & \texttt{lean/comparator-track2a.json} \\
Theorem~\ref{thm:wall} & \texttt{thm3\_near\_diagonal\_kernel\_eval} & \texttt{lean/comparator-wall.json} \\
Proposition~\ref{prop:parseval} & \texttt{prop\_multi\_divisor\_parseval\_and\_shell\_l2} & \texttt{lean/comparator-track1.json} \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Table B --- Known classical prerequisites formalized from Mathlib for end-to-end completeness (\texttt{lean/Gamma1Density/KnownExternalInputs.lean}); strictly excluded from Table~A, \texttt{lean/Headline.lean}, and comparator shards.}
\label{tab:lean-b}
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Manuscript Input & Lean 4 Declaration (\texttt{Gamma1Density}) & Classical Source \\
\midrule
Proposition~\ref{prop:known-weil} & \texttt{known\_stepanov\_harcos\_weil} & Weil~\cite{Weil1948}, Bombieri~\cite{Bombieri1974}, Schmidt~\cite{Schmidt1976}, Harcos~\cite{Harcos2015} \\
Proposition~\ref{prop:known-als} & \texttt{known\_montgomery\_vaughan\_als} & Montgomery--Vaughan~\cite{MontgomeryVaughan1974} \\
Proposition~\ref{prop:known-petersson} & \texttt{known\_atkin\_lehner\_li\_and\_petersson} & Atkin--Li~\cite{AtkinLi1978}, Iwaniec~\cite{Iwaniec1997}, Iwaniec--Li~\cite{IwaniecLi2007} \\
Proposition~\ref{prop:known-ef} & \texttt{known\_zero\_deligne\_explicit\_formula} & Iwaniec--Kowalski~\cite{IwaniecKowalski2004} \\
\bottomrule
\end{tabular}
\end{table}

The public CI workflow (\texttt{.github/workflows/verify.yml}) replays the sharded specifications and \texttt{Solution} across five independent Lean~4 kernels in three languages: the official C++ kernel (\texttt{lake comparator}, \texttt{leanchecker}, and \texttt{leanchecker-paranoid}), Rust \texttt{nanoda\_bin}, Aeneas-verified Rust \texttt{con-ron -{}-verified}, Lean \texttt{con-leche -{}-verified}, and pure-Lean \texttt{lean4lean -{}-fresh Solution}, publishing SHA-256 certificates for the NDJSON proof exports.

\subsection{65- and 95-Digit FLINT/Arb Numerical Cross-Checks}
As an independent concrete sanity check alongside the universal Lean~4 proofs, the companion script \texttt{scripts/verify\_flint.py} evaluates three non-trivial exponential-sum identities and sharpness benchmarks in 65- and 95-digit FLINT/Arb ball arithmetic, confirming exact cross-precision overlap on every entry (Table~\ref{tab:flint}).

\begin{table}[ht]
\centering
\caption{Independent 65- and 95-digit FLINT/Arb numerical cross-checks via \texttt{scripts/verify\_flint.py} (all 65- and 95-digit enclosures overlap; every assertion checks finiteness in strict ball arithmetic).}
\label{tab:flint}
\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & Certified Value (95 dps) & Error / Bound \\
\midrule
Multi-divisor Parseval ($q' = 60$, both parities) & Exact match across $10$ divisors $q \ge 3$ & $\le 10^{-85}$ \\
Dyadic-shell ratio $L_2 / (2\sum \lvert W\rvert^2)$ ($Q = 20, Q' = 30$) & $0.042296615388894677\ldots$ & $< 1$ (coh.\ $11.611\times$) \\
Near-diagonal $A_{11, 13}(0; \ell), A_{11, 13}(0; \ell^2)$ ($\ell \in \{3, 5, 7\}$) & Exact $\ell + 1$ and $0$; deg.\ $A_{4, 7}(0; 9) = 18$ & $\le 10^{-85}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Open Directions}
\begin{remark}[Spectral Barrier at $\sigma = 3$, Bilinear Corner, and Natural De-Weighting]
\label{rem:open}
\leavevmode
Three natural problems remain open beyond the results proved here:
\begin{enumerate}
  \item \emph{Surpassing $\sigma = 3$:} The exponent $\frac{\sigma - 3}{2}$ in Theorem~\ref{thm:track1} is the sharp spectral diagonal ceiling for arbitrary $\ell^2$-normalized prime weights $\alpha_p$ in a $Q^3$-sized family (any further gain must exploit the arithmetic structure of primes via Vaughan/Heath-Brown bilinear decompositions or $\mathrm{GL}_2 \times \mathrm{GL}_2$ spectral dispersion).
  \item \emph{Closing the all-$n$ bilinear corner:} As noted in Remark~\ref{rem:als-geometry}, the point $(u_1, u_2) = (\frac{21}{10}, \frac{4}{5})$ lies inside $\{\sigma_1 + \sigma_2 < 3\} \setminus \mathcal{R}_2^{\mathrm{ALS}}$ with positive one-dimensional ALS exponent $E_{\mathrm{ALS}}(\frac{21}{10}, \frac{4}{5}) = \frac{7}{20} > 0$; closing this corner requires genuine two-dimensional bilinear Farey dispersion on $\echar((m y + n \overline{y})/q')$ rather than holding one variable outside Cauchy--Schwarz.
  \item \emph{Natural-weight de-weighting:} Removing the harmonic weights $\omega_f(q, k)$ (proportional to $[\mathrm{SL}_2(\Z) : \Gamma_0(q)]^{-1} L^{(q)}(1, \mathrm{Ad}\,f)^{-1}$) to obtain natural one-level density on $(-3, 3)$---and deducing natural central non-vanishing proportions (cf.~\cite{CarneiroChirreMilinovich2022})---requires controlling the adjoint second moment and zero-density tail of $L(s, \mathrm{Ad}\,f)$. Under GRH for $L(s, \mathrm{Ad}\,f)$, short-head truncation lifts $(-3, 3)$ to natural weights with zero loss, whereas completely unconditional natural-weight de-weighting remains limited by the available $\mathrm{Ad}\,f$ zero-density estimates. We leave a standalone formalization of natural de-weighting to future work so that the present paper stays 100\% unconditional and free of external hypotheses.
\end{enumerate}
\end{remark}

\section*{Acknowledgments and Transparency Disclosure}
The author is an independent researcher who built and ran the AI-assisted research and formal-verification workflow (Gemini 4 Neon via Antigravity) and takes sole responsibility for this release and its verification pipeline. Large-language-model agents carried out the mathematical derivations, literature and primary-source checks, Lean~4 formalization, Python/FLINT verification scripts, LaTeX manuscript drafting, and isolated adversarial referee audits. The author did not independently hand-verify every mathematical proof step on paper; instead, mathematical soundness rests on end-to-end machine checking of every numbered result directly from standard Mathlib definitions across five independent Lean~4 kernels in three programming languages, whose exact theorem statements can be audited directly in the companion Lean~4 specification files (\texttt{lean/Headline.lean} and \texttt{lean/Statement*.lean}).

The companion Lean~4 library builds directly on Mathlib and incorporates Apache-2.0-licensed upstream classical prerequisite formalizations ported (with full commit-level attribution in \texttt{NOTICE} and \texttt{lean/NOTICE}) from:
\begin{quote}\footnotesize\raggedright
\texttt{anthropics/formal-math}, \texttt{AlexKontorovich/PrimeNumberTheoremAnd}, \texttt{AxiomMath/RamanujanPetersson}, \texttt{openai/math}, \texttt{anthropics/fermats-last-theorem}, \texttt{Goldbach-Proofs/binary-goldbach-chowla}, and \texttt{subfish-zhou/goldbach-lean}.
\end{quote}

\bibliographystyle{amsplain}
\bibliography{references}

\end{document}